\documentclass[11pt,a4paper]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\else
  \usepackage{fontspec}
\fi
\usepackage[french]{babel}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{float}
\usepackage[margin=2.8cm]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem*{remarque}{Remarque}

\title{«~Le triangulaire d'un carré~» : une note inédite\\
attribuée à Sophie Germain (BnF, NAF 4073)}
\author{Michel Hua\\\small Chercheur indépendant}
\date{Novembre 2026, révisé en décembre 2026}

\begin{document}
\maketitle

\begin{abstract}
Le volume NAF 4073 de la Bibliothèque nationale de France réunit des lettres
adressées à Sophie Germain ou écrites par elle. Au verso du feuillet~32,
couverture d'une lettre non signée du 13~mars 1814, une note énonce :
«~le triangulaire d'un quarré est la somme des quarrés des deux Triangulaires
consécutifs~», soit $T_{n-1}^2 + T_n^2 = T_{n^2}$ pour les nombres
triangulaires $T_k = k(k+1)/2$. C'est la seule ligne de mathématiques du
volume, et aucun catalogue ni aucune étude consultée ne la mentionne. La note
est de la main de Germain : un manuscrit qui lui est attribué, daté
«~vers 1797~» et reproduit par Alexanderson \cite{alexanderson}, contient la
même identité dans la même notation, et l'écrit en symboles comme la note la
dit en mots. L'identité était connue, la note ne l'était pas. Une dernière
section rattache au calcul de Germain des résultats classiques sur les sommes
de puissances, dus à Faulhaber, Tits et Edwards. Tous les énoncés sont
démontrés en Lean~4.
\end{abstract}

Les manuscrits de Sophie Germain conservés à la Bibliothèque nationale de
France ont surtout été étudiés pour sa théorie des nombres
\cite{laubenbacher-pengelley}. Le volume NAF 4073 est d'une autre nature :
c'est un recueil de lettres. Sa transcription, vue par vue, n'y a trouvé
qu'une ligne de mathématiques, écrite au dos d'une enveloppe de 1814.

La section~\ref{sec:feuillet} décrit le feuillet. La
section~\ref{sec:identite} explique l'identité et la démontre en suivant le
calcul de Germain. La section~\ref{sec:main} établit la main et la date à
l'aide d'un autre manuscrit, publié par Alexanderson. La
section~\ref{sec:prolongements} rattache à ce calcul des résultats connus
sur les sommes de puissances.

\section{Le feuillet}\label{sec:feuillet}

NAF 4073 vient des papiers de Guillaume Libri, et les catalogues n'y voient
que des lettres : «~Lettres adressées à Sophie Germain ou écrites par elle~»
pour Delisle \cite[p.~183]{delisle} ; «~Lettres de Delambre, Joseph Fourier,
Sophie Germain, Lagrange, Lalande et G.~Libri~» pour la notice actuelle de la
BnF. Le volume est numérisé dans Gallica \cite{gallica}.

Le feuillet~32 enveloppait une lettre non signée du 13~mars 1814, que
Charles Henry a publiée en entier \cite[n\textsuperscript{o}~XVII,
p.~637--638]{henry}. Le verso (vue~42 de Gallica) porte l'adresse,
«~Mademoiselle Germain, rue Sainte-Croix-de-la-Bretonnerie~», à Paris, dont
le numéro a été recouvert après coup par deux larges boucles d'encre, et un
cachet postal. En haut du feuillet, tête-bêche par rapport à l'adresse, une
autre main a écrit une note (figure~\ref{fig:f32v}). La voici telle que la transcrit l'édition, avec
son apparat ; les crochets marquent la restitution, les appels renvoient aux
notes de l'éditeur.

\begin{center}
\fbox{\begin{minipage}{0.9\textwidth}\small
\medskip
\centerline{\textsc{NAF 4073, f.~32v (vue 42)}}
\[
\left(\frac{(n^2-n)}{2}\right)^2 + \left(\frac{(n^2+n)}{2}\right)^2
= \frac{n^4+n^2}{2}
\]
\smallskip
$1 + 64 \quad 189$\,\textsuperscript{a}

\smallskip
le triangulaire d'un quarré est la somme des quarrés des deux Triangulaires
consécu[tifs]\,\textsuperscript{b,\,c}

\medskip
\hrule
\medskip
\footnotesize
\textsuperscript{a}\,Les nombres sont écrits sur une seule ligne ; un trait
horizontal continu part du signe plus et traverse $64$ jusqu'au premier
chiffre de $189$, qu'une première lecture avait pris pour un second signe
plus suivi de $49$. Relu $189$ sur l'agrandissement de la vue par un humain
(Michel Hua), le 25~novembre 2026. Le trait peut être une rature. Rien ne
rattache explicitement cette ligne à l'égalité qui la précède.

\textsuperscript{b}\,Le dernier mot est coupé par la reliure au bord du
feuillet : les lettres «~consécu~» sont entières, la suite est prise dans le
fond du cahier.

\textsuperscript{c}\,Cette note est écrite à l'encre, tête-bêche par rapport
à l'adresse, en haut du feuillet ; la main n'est pas celle de la lettre. Elle
est plus rapide et plus anguleuse, et rappelle celle de la lettre du
18~avril 1831 aux vues~27 à~29, sans que quinze mots suffisent à
l'établir : la présente lecture ne tranche pas.
\medskip
\end{minipage}}
\end{center}

\begin{figure}[ht]
\centering
\includegraphics[width=0.6\textwidth]{naf-4073-f32v.png}
\caption{BnF, NAF 4073, f.~32v (vue~42), partie haute : la formule, la ligne
$1 + 64 \quad 189$ et, à droite, la phrase ; en bas à gauche, l'adresse.
Source : gallica.bnf.fr / Bibliothèque nationale de France,
\url{https://gallica.bnf.fr/ark:/12148/btv1b10089787b/f42.item}.
Reproduction exclue de la licence de l'article.}
\label{fig:f32v}
\end{figure}

En graphie moderne : «~le triangulaire d'un carré est la somme des carrés
des deux triangulaires consécutifs~». Sur le feuillet, la formule est en haut et la phrase plus bas à droite, en
cinq lignes courtes ; la ligne de nombres est à gauche, sous la formule. La
note~c est celle de la transcription, écrite avant le rapprochement avec le
manuscrit publié par Alexanderson ; la section~\ref{sec:main} dit pourquoi
l'attribution peut aujourd'hui aller plus loin.

Henry ne dit pas un mot de cette note, alors qu'il imprime la lettre qu'elle
recouvre. Elle ne figure ni dans les catalogues \cite{delisle,omont}, ni
dans l'étude des lettres de Germain conservées à Florence \cite{delcentina},
ni dans les travaux sur ses manuscrits de théorie des nombres
\cite{delcentina2008,laubenbacher-pengelley}. Del~Centina et Fiocca, qui retracent
le sort de sa correspondance, ne citent NAF 4073 que pour les lettres
qu'Henry a éditées, et leur inventaire recense la lettre du 13~mars 1814 sans
dire un mot de sa couverture \cite{delcentina-fiocca}. Interrogée par
l'auteur, A.~Fiocca ne connaissait pas la note et ne la sait signalée nulle
part (communication personnelle, 1\textsuperscript{er}~décembre 2026).

\section{L'identité}\label{sec:identite}

Notons $T_k = 1 + 2 + \cdots + k = k(k+1)/2$ le $k$-ième nombre
triangulaire, la somme des entiers de $1$ à $k$, ainsi nommé parce que
$T_k$ points se rangent en triangle de côté $k$ : $T_1 = 1$, $T_2 = 3$,
$T_3 = 6$, $T_4 = 10$\dots{} \cite[A000217]{oeis} «~Le triangulaire d'un carré~» est
$T_{n^2}$, le triangulaire d'indice $n^2$ ; «~le carré d'un triangulaire~»
est $T_k^2$, c'est-à-dire $(T_k)^2$, à ne pas confondre avec $T_{k^2}$.

La formule $1 + 2 + \cdots + k = k(k+1)/2$ est celle de l'anecdote de Gauss
écolier : prié de faire la somme des entiers de $1$ à $100$, il l'aurait
donnée sur-le-champ, $5050$, en associant les termes deux à deux,
$1 + 100 = 2 + 99 = \cdots = 101$, cinquante fois. En général, écrire la
somme à l'endroit et à l'envers donne $k$ paires valant chacune $k+1$, d'où
$2T_k = k(k+1)$. L'histoire a enflé avec les récits ; le plus ancien, celui
de Sartorius von Waltershausen en 1856, ne donne ni la suite ni le nombre
$100$ \cite{hayes}. La formule, elle, est bien plus vieille que Gauss.

\begin{figure}[H]
\centering
\begin{tikzpicture}[scale=0.55]
  \foreach \i in {1,...,5} {
    \foreach \j in {1,...,\i} {
      \fill[blue!35] (\j-1, 5-\i) rectangle ++(1,1);
    }
    \pgfmathtruncatemacro{\r}{\i+1}
    \foreach \j in {\r,...,6} {
      \fill[orange!35] (\j-1, 5-\i) rectangle ++(1,1);
    }
  }
  \draw[step=1, gray!70] (0,0) grid (6,5);
  \draw[thick] (0,0) rectangle (6,5);
  \node[left] at (0,2.5) {$k = 5$};
  \node[below] at (3,0) {$k + 1 = 6$};
\end{tikzpicture}
\caption{$2T_k = k(k+1)$ : deux escaliers de $T_5 = 15$ cases, l'un
retourné, remplissent un rectangle $5 \times 6$. Chaque ligne compte
$k + 1$ cases, comme chaque paire $1 + 100$, $2 + 99$\dots{} de Gauss
vaut $101$.}
\label{fig:gauss}
\end{figure}

Sur le feuillet, les deux nombres élevés au carré,
$(n^2-n)/2$ et $(n^2+n)/2$, sont $T_{n-1}$ et $T_n$, et le second membre,
$(n^4+n^2)/2 = n^2(n^2+1)/2$, est $T_{n^2}$. La note dit donc
\begin{equation}\label{eq:note}
T_{n-1}^{2} + T_n^{2} = T_{n^2}.
\end{equation}
Pour $n = 2$, $1^2 + 3^2 = 10 = T_4$ ; pour $n = 3$, $3^2 + 6^2 = 45 = T_9$ ;
pour $n = 4$, $6^2 + 10^2 = 136 = T_{16}$. La suite $1, 10, 45, 136,
325, \dots$ des $T_{n^2}$ est la suite A037270 de l'OEIS, où l'identité
figure parmi les formules depuis 2013, sans référence historique
\cite[A037270]{oeis}. La phrase française dit cela, et
un peu plus : «~les deux Triangulaires consécutifs~» ne sont pas n'importe
quels triangulaires qui se suivent, ce sont les deux dont le carré $n^2$ est
la somme, puisque $T_{n-1} + T_n = n^2$.

\begin{proposition}\label{prop:note}
Pour tout entier $n \geq 1$, $T_{n-1}^2 + T_n^2 = T_{n^2}$.
\end{proposition}

\begin{proof}
La preuve suit le calcul du manuscrit reproduit par Alexanderson
(figure~\ref{fig:quaritch}). On développe les deux carrés :
\[
\left(\frac{n^2+n}{2}\right)^2 = \frac{n^4 + 2n^3 + n^2}{4},
\qquad
\left(\frac{n^2-n}{2}\right)^2 = \frac{n^4 - 2n^3 + n^2}{4}.
\]
Dans la somme, les termes $\pm 2n^3$ se détruisent :
\[
T_n^2 + T_{n-1}^2 = \frac{2n^4 + 2n^2}{4} = \frac{n^4 + n^2}{2}
= \frac{n^2(n^2+1)}{2} = T_{n^2}.
\]
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}[scale=0.6]
\draw[blue!50, rounded corners=2pt] (0.000,0.350) -- (-1.350,-1.932) -- (1.350,-1.932) -- cycle;
\draw[blue!50, rounded corners=2pt] (-1.500,-2.248) -- (-2.850,-4.530) -- (-0.150,-4.530) -- cycle;
\draw[blue!50, rounded corners=2pt] (1.500,-2.248) -- (0.150,-4.530) -- (2.850,-4.530) -- cycle;
\draw[orange!70, rounded corners=2pt] (-0.800,-2.398) -- (0.800,-2.398) -- (0.000,-3.814) -- cycle;
\draw[blue!50, rounded corners=2pt] (-3.000,-4.846) -- (-4.350,-7.128) -- (-1.650,-7.128) -- cycle;
\draw[blue!50, rounded corners=2pt] (0.000,-4.846) -- (-1.350,-7.128) -- (1.350,-7.128) -- cycle;
\draw[blue!50, rounded corners=2pt] (3.000,-4.846) -- (1.650,-7.128) -- (4.350,-7.128) -- cycle;
\draw[orange!70, rounded corners=2pt] (-2.300,-4.996) -- (-0.700,-4.996) -- (-1.500,-6.412) -- cycle;
\draw[orange!70, rounded corners=2pt] (0.700,-4.996) -- (2.300,-4.996) -- (1.500,-6.412) -- cycle;
\fill[blue!70] (0.000,0.000) circle (0.17);
\fill[blue!70] (-0.500,-0.866) circle (0.17);
\fill[blue!70] (0.500,-0.866) circle (0.17);
\fill[blue!70] (-1.000,-1.732) circle (0.17);
\fill[blue!70] (0.000,-1.732) circle (0.17);
\fill[blue!70] (1.000,-1.732) circle (0.17);
\fill[blue!70] (-1.500,-2.598) circle (0.17);
\fill[orange!85!black] (-0.500,-2.598) circle (0.17);
\fill[orange!85!black] (0.500,-2.598) circle (0.17);
\fill[blue!70] (1.500,-2.598) circle (0.17);
\fill[blue!70] (-2.000,-3.464) circle (0.17);
\fill[blue!70] (-1.000,-3.464) circle (0.17);
\fill[orange!85!black] (0.000,-3.464) circle (0.17);
\fill[blue!70] (1.000,-3.464) circle (0.17);
\fill[blue!70] (2.000,-3.464) circle (0.17);
\fill[blue!70] (-2.500,-4.330) circle (0.17);
\fill[blue!70] (-1.500,-4.330) circle (0.17);
\fill[blue!70] (-0.500,-4.330) circle (0.17);
\fill[blue!70] (0.500,-4.330) circle (0.17);
\fill[blue!70] (1.500,-4.330) circle (0.17);
\fill[blue!70] (2.500,-4.330) circle (0.17);
\fill[blue!70] (-3.000,-5.196) circle (0.17);
\fill[orange!85!black] (-2.000,-5.196) circle (0.17);
\fill[orange!85!black] (-1.000,-5.196) circle (0.17);
\fill[blue!70] (0.000,-5.196) circle (0.17);
\fill[orange!85!black] (1.000,-5.196) circle (0.17);
\fill[orange!85!black] (2.000,-5.196) circle (0.17);
\fill[blue!70] (3.000,-5.196) circle (0.17);
\fill[blue!70] (-3.500,-6.062) circle (0.17);
\fill[blue!70] (-2.500,-6.062) circle (0.17);
\fill[orange!85!black] (-1.500,-6.062) circle (0.17);
\fill[blue!70] (-0.500,-6.062) circle (0.17);
\fill[blue!70] (0.500,-6.062) circle (0.17);
\fill[orange!85!black] (1.500,-6.062) circle (0.17);
\fill[blue!70] (2.500,-6.062) circle (0.17);
\fill[blue!70] (3.500,-6.062) circle (0.17);
\fill[blue!70] (-4.000,-6.928) circle (0.17);
\fill[blue!70] (-3.000,-6.928) circle (0.17);
\fill[blue!70] (-2.000,-6.928) circle (0.17);
\fill[blue!70] (-1.000,-6.928) circle (0.17);
\fill[blue!70] (0.000,-6.928) circle (0.17);
\fill[blue!70] (1.000,-6.928) circle (0.17);
\fill[blue!70] (2.000,-6.928) circle (0.17);
\fill[blue!70] (3.000,-6.928) circle (0.17);
\fill[blue!70] (4.000,-6.928) circle (0.17);
\end{tikzpicture}
\caption{L'identité \eqref{eq:note} pour $n = 3$ : le triangle de côté
$n^2 = 9$ ($T_9 = 45$ points) se découpe en $T_3 = 6$ triangles de côté $3$
(en bleu, $6 \times 6 = 36$ points) et $T_2 = 3$ triangles renversés de côté
$2$ (en orange, $3 \times 3 = 9$ points) : $T_9 = T_3^2 + T_2^2$. Le même
découpage d'un triangle de côté $mn$ en triangles de côté $n$ et $n - 1$
donne $T_{mn} = T_m T_n + T_{m-1} T_{n-1}$ (proposition~\ref{prop:produit}).
Nelsen donne une preuve sans mots du même genre pour le cas $m = 2$,
$3T_n + T_{n-1} = T_{2n}$ \cite[p.~104]{nelsen}.}
\label{fig:note}
\end{figure}

Le même développement donne les deux résultats du manuscrit. Dans la
différence, ce sont les termes $n^4$ et $n^2$ qui se détruisent, et il reste
$T_n^2 - T_{n-1}^2 = 4n^3/4 = n^3$, d'où la proposition de Lagrange
en ajoutant ces égalités de $1$ à $n$ ; dans la somme, ce sont les cubes qui
s'en vont, et il reste $T_{n^2}$. On peut aussi raisonner sans développer :
avec $a = T_{n-1}$ et $b = T_n$, on a $a + b = n^2$ et $b - a = n$, donc
$a^2 + b^2 = \frac12\big((a+b)^2 + (b-a)^2\big) = \frac12(n^4+n^2)$. La
phrase du feuillet suit plutôt cet ordre-là : un carré, puis les deux
triangulaires dont il est la somme et dont sa racine est la différence.
Rien de tout cela ne dépasse ce qu'on savait faire en 1797.

\begin{remarque}[La ligne $1 + 64 \quad 189$]
Elle n'instancie pas l'identité : $1 + 64 = 65$, et $189$ n'est ni
triangulaire ni carré. Pourtant $1 = 1^3$, $64 = 4^3$, et
\[
189 = 4^3 + 5^3 = T_{25} - T_{16} = T_{5^2} - T_{4^2}
\]
est l'écart entre deux termes consécutifs de la suite des $T_{n^2}$, celle
de la note ; cet écart est toujours une somme de deux cubes consécutifs, un «~nombre
cubique centré~» \cite[A005898]{oeis}
(proposition~\ref{prop:pas}). La ligne pourrait donc être un essai qui
ramène la note aux cubes de la question de Lagrange.
\end{remarque}

\section{La main et la date}\label{sec:main}

Le rapprochement est dû à Georg Essl, en réponse à une question posée sur
History of Science and Mathematics \cite{essl}. En 2012,
G.~L.~Alexanderson a reproduit un manuscrit non signé, vendu par la librairie
Bernard Quaritch dans les années 1990, daté par elle «~vers 1797~» et
attribué à Germain ; il l'a fait reproduire en couverture du
\emph{Bulletin of the AMS} d'avril 2012 \cite{alexanderson}. La page commence
par «~La Grange m'ayant proposé de démontrer / Que le quarré d'un
triangulaire quelconque est égal à la somme des cubes de tous les nombres
naturels pris depuis 1 jusqu'à $n$ inclusivement~». Avec $T_n = 1 + 2 +
\cdots + n$, c'est l'identité de Nicomaque,
$(1 + 2 + \cdots + n)^2 = 1^3 + 2^3 + \cdots + n^3$
\cite[A000537]{oeis}. La preuve tient dans
une différence :
$\big(\frac{n^2+n}{2}\big)^2 - \big(\frac{n^2-n}{2}\big)^2 = n^3$,
c'est-à-dire $T_n^2 - T_{n-1}^2 = n^3$ ; en ajoutant ces égalités de
$1$ à $n$, les termes se compensent deux à deux et il reste
$T_n^2 = 1^3 + \cdots + n^3$. Sous un trait vient la somme des deux mêmes
carrés : «~J'ai aussi remarqué que~»
$\big(\frac{n^2+n}{2}\big)^2 + \big(\frac{n^2-n}{2}\big)^2 = \frac{n^4+n^2}{2}$,
«~donc~» $\Delta^a + \Delta^{a-1} = \square^a$ et
\[
\square^{\Delta^a} + \square^{\Delta^{a-1}} = \Delta^{\square^a}
\]
\cite[p.~330]{alexanderson} (figure~\ref{fig:quaritch}). Germain note $\Delta^a$ le triangulaire de $a$,
c'est-à-dire $T_a$, et $\square^a$ le carré de $a$ ; l'exposant est un indice, non
une puissance. La première ligne dit donc $T_a + T_{a-1} = a^2$, et la
seconde $T_a^2 + T_{a-1}^2 = T_{a^2}$, qui est \eqref{eq:note} avec $a$
pour $n$. Lue à voix haute, cette seconde ligne est la phrase de NAF 4073 :
le carré du triangulaire de $a$ et celui du triangulaire de $a-1$ font le
triangulaire du carré de $a$. Alexanderson ne parle pas de NAF 4073.

La page s'achève sur une dernière ligne, «~d'où on tire~»
\[
\Delta^a + \Delta^{a-1} + \Delta^{\square^a}
= \square^a + \square^{\Delta^a} + \square^{\Delta^{a-1}},
\]
soit $T_a + T_{a-1} + T_{a^2} = a^2 + T_a^2 + T_{a-1}^2$ : une somme de
trois triangulaires égale à une somme de trois carrés. C'est la somme des
deux lignes précédentes (proposition~\ref{prop:puissances}), et c'est elle
qu'Alexanderson met en avant, en la rapprochant de l'énoncé de Fermat
(1636) sur les sommes de nombres triangulaires, carrés et pentagonaux
\cite[p.~329]{alexanderson}. Il ne relève pas sa forme, pourtant curieuse.
Chaque terme d'un membre a son correspondant dans l'autre, $\Delta$ et $\square$
échangés, $\Delta^a$ avec $\square^a$, $\Delta^{\square^a}$ avec
$\square^{\Delta^a}$, et $\Delta^{a-1}$ avec $\square^{\Delta^{a-1}}$. La
ligne n'apprend rien que les deux précédentes ne disent, mais elle les
réunit en une égalité où triangulaires et carrés se répondent ; c'est
peut-être ce qui a fait écrire à Germain cette troisième ligne.

\begin{figure}[ht]
\centering
\includegraphics[width=0.85\textwidth]{quaritch-germain.png}
\caption{Le manuscrit attribué à Germain, vendu par Bernard Quaritch et daté
par lui «~vers 1797~», tel que le reproduit Alexanderson
\cite[fig.~2, p.~330]{alexanderson}. En haut, la question de Lagrange et la
différence qui donne $n^3$ ; sous le trait, «~J'ai aussi remarqué que~», la
somme, puis les mêmes égalités écrites avec $\Delta$ et $\square$.}
\label{fig:quaritch}
\end{figure}

L'argument qui pèse le plus est textuel. Les deux témoins écrivent la
formule de la même façon : mêmes termes $(n^2 \pm n)/2$ entre parenthèses,
l'exposant hors de la parenthèse, même second membre $(n^4+n^2)/2$ là où
$n^2(n^2+1)/2$ viendrait aussi naturellement ; et la phrase de NAF 4073 dit
en mots ce que le manuscrit Quaritch dit en symboles. S'y ajoute le support,
une lettre adressée à Germain, chez elle, restée dans ses papiers avant de
passer par Libri. L'écriture, enfin, est compatible avec celle de la figure~2 d'Alexanderson et avec
la lettre de Germain à Libri du 18~avril 1831 reliée dans le même volume
(vues~27 à 29) : même inclinaison, même \emph{q} de «~quarré~», même
liaison dans «~est~». A.~Fiocca juge l'attribution «~très fondée~», pour
les deux raisons du support et de l'écriture (communication personnelle).

Le support date la note par en bas : elle est postérieure au 13~mars 1814,
puisque le feuillet avait d'abord servi d'enveloppe. Le manuscrit Quaritch
n'est daté que par le libraire. Si les deux témoins sont bien de Germain, la
note de NAF 4073 montre qu'elle est revenue à cette identité au moins
seize ans après la date qu'on donne à la première rédaction ; on ignore
pourquoi.

L'identité est classique, et l'on savait par Alexanderson que Germain la
connaissait. On ignorait qu'elle l'avait recopiée, après 1814, au dos d'une
enveloppe restée dans ses lettres : les catalogues de NAF 4073 n'y voient que
de la correspondance, et la ligne de théorie des nombres a échappé à ceux
qui l'ont catalogué ou édité.

\section*{Questions ouvertes}

Le fonds Germain de la Biblioteca Moreniana, à Florence, plus de deux cents
feuillets \cite{delcentina}, ne contient, selon A.~Fiocca, ni autre copie
de cette identité ni de la lettre (communication personnelle). Reste à
savoir pourquoi Germain est revenue à cette identité après 1814, et si une
expertise paléographique en règle, à partir du fac-similé de Gallica et de
la figure~2 d'Alexanderson, confirmerait la comparaison des écritures.

\section{Le calcul de Germain prolongé}\label{sec:prolongements}

Le manuscrit Quaritch tient en deux gestes : développer
$\big(\frac{n^2 \pm n}{2}\big)^2$, puis comparer la différence et la somme des
deux carrés. Cette section mène ces gestes plus loin que Germain ; rien de ce
qui suit n'est sur les feuillets. Les propositions~\ref{prop:nicomaque}
à~\ref{prop:puissances} sont des identités élémentaires, sans doute connues.
Les systèmes des propositions~\ref{prop:sommes} et~\ref{prop:sommes-paires},
leur forme matricielle et la divisibilité par $T_n^2$ sont dus à Tits et à
Edwards \cite{tits,edwards}, et les polynômes eux-mêmes étaient connus de
Faulhaber \cite{knuth}. L'apport de cette section est de les relier au calcul
de Germain, avec des preuves complètes. Partout $n \geq 1$ et
$T_0 = 0$.

\begin{proposition}\label{prop:nicomaque}
$T_{n^2} = 2\,T_n^2 - n^3$ : le triangulaire d'un carré vaut deux fois la
somme des $n$ premiers cubes, moins le dernier.
\end{proposition}

\begin{proof}
La différence de Germain donne $T_{n-1}^2 = T_n^2 - n^3$ ; on le porte dans
\eqref{eq:note}. Pour $n = 3$ : $T_9 = 2 \cdot 36 - 27 = 45$.
\end{proof}

\begin{proposition}\label{prop:produit}
Pour tous $m, n \geq 1$, $T_{mn} = T_m\,T_n + T_{m-1}\,T_{n-1}$.
\end{proposition}

\begin{proof}
$4\,(T_m T_n + T_{m-1} T_{n-1}) = mn\big[(m+1)(n+1) + (m-1)(n-1)\big]
= mn\,(2mn + 2) = 4\,T_{mn}$. Les termes croisés $\pm(m+n)$ se détruisent,
comme les $\pm 2n^3$ chez Germain.
\end{proof}

Pour $m = n$, c'est \eqref{eq:note} ; pour $m = 2$, c'est
$T_{2n} = 3T_n + T_{n-1}$, que Nelsen illustre sans mots \cite[p.~104]{nelsen}. La proposition donne aussi le
triangulaire de toute puissance de $n$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.42]
\fill[blue!60] (0,-1) circle (0.3);
\fill[blue!60] (0,-2) circle (0.3);
\fill[blue!60] (1,-2) circle (0.3);
\fill[blue!60] (0,-3) circle (0.3);
\fill[blue!60] (1,-3) circle (0.3);
\fill[blue!60] (2,-3) circle (0.3);
\fill[blue!60] (0,-4) circle (0.3);
\fill[blue!60] (1,-4) circle (0.3);
\fill[blue!60] (2,-4) circle (0.3);
\fill[blue!60] (3,-4) circle (0.3);
\fill[blue!60] (0,-5) circle (0.3);
\fill[blue!60] (1,-5) circle (0.3);
\fill[blue!60] (2,-5) circle (0.3);
\fill[blue!60] (3,-5) circle (0.3);
\fill[blue!60] (4,-5) circle (0.3);
\fill[teal!70] (0,-6) circle (0.3);
\fill[orange!85!black] (1,-6) circle (0.3);
\fill[orange!85!black] (2,-6) circle (0.3);
\fill[orange!85!black] (3,-6) circle (0.3);
\fill[orange!85!black] (4,-6) circle (0.3);
\fill[violet!60] (5,-6) circle (0.3);
\fill[teal!70] (0,-7) circle (0.3);
\fill[teal!70] (1,-7) circle (0.3);
\fill[orange!85!black] (2,-7) circle (0.3);
\fill[orange!85!black] (3,-7) circle (0.3);
\fill[orange!85!black] (4,-7) circle (0.3);
\fill[violet!60] (5,-7) circle (0.3);
\fill[violet!60] (6,-7) circle (0.3);
\fill[teal!70] (0,-8) circle (0.3);
\fill[teal!70] (1,-8) circle (0.3);
\fill[teal!70] (2,-8) circle (0.3);
\fill[orange!85!black] (3,-8) circle (0.3);
\fill[orange!85!black] (4,-8) circle (0.3);
\fill[violet!60] (5,-8) circle (0.3);
\fill[violet!60] (6,-8) circle (0.3);
\fill[violet!60] (7,-8) circle (0.3);
\fill[teal!70] (0,-9) circle (0.3);
\fill[teal!70] (1,-9) circle (0.3);
\fill[teal!70] (2,-9) circle (0.3);
\fill[teal!70] (3,-9) circle (0.3);
\fill[orange!85!black] (4,-9) circle (0.3);
\fill[violet!60] (5,-9) circle (0.3);
\fill[violet!60] (6,-9) circle (0.3);
\fill[violet!60] (7,-9) circle (0.3);
\fill[violet!60] (8,-9) circle (0.3);
\fill[teal!70] (0,-10) circle (0.3);
\fill[teal!70] (1,-10) circle (0.3);
\fill[teal!70] (2,-10) circle (0.3);
\fill[teal!70] (3,-10) circle (0.3);
\fill[teal!70] (4,-10) circle (0.3);
\fill[violet!60] (5,-10) circle (0.3);
\fill[violet!60] (6,-10) circle (0.3);
\fill[violet!60] (7,-10) circle (0.3);
\fill[violet!60] (8,-10) circle (0.3);
\fill[violet!60] (9,-10) circle (0.3);
\draw[gray!70, thick] (-0.5,-5.5) -- (4.5,-5.5);
\draw[gray!70, thick] (4.5,-5.5) -- (4.5,-10.5);
\draw[gray!70, thick] (0.5,-5.5) -- (0.5,-6.5) -- (1.5,-6.5) -- (1.5,-7.5) -- (2.5,-7.5) -- (2.5,-8.5) -- (3.5,-8.5) -- (3.5,-9.5) -- (4.5,-9.5) -- (4.5,-10.5);
\end{tikzpicture}
\caption{$T_{2n} = 3T_n + T_{n-1}$ pour $n = 5$, d'après Nelsen
\cite[p.~104]{nelsen} : l'escalier de $T_{10} = 55$ points se découpe en
trois escaliers de $T_5 = 15$ points (en bleu, en vert et en violet) et un
de $T_4 = 10$ points (en orange) ; le carré $5 \times 5$ du bas à gauche vaut
$T_5 + T_4$.}
\label{fig:nelsen}
\end{figure}

\begin{proposition}\label{prop:puissance-n}
Pour $k \geq 2$ et $0 < j < k$,
\[
T_{n^k} = T_{n^j}\,T_{n^{k-j}} + T_{n^j - 1}\,T_{n^{k-j} - 1}.
\]
Si $k = 2j$ est pair, $T_{n^{2j}} = T_{n^j}^2 + T_{n^j - 1}^2$ : le
triangulaire d'une puissance paire est la somme des carrés de deux
triangulaires consécutifs. Enfin
\[
T_{n^k} - T_{(n-1)^k}
= \frac{\big(n^k - (n-1)^k\big)\big(n^k + (n-1)^k + 1\big)}{2}.
\]
\end{proposition}

\begin{proof}
La première égalité est la proposition~\ref{prop:produit} avec $m = n^j$ et
$n^{k-j}$ ; la deuxième en est le cas $j = k - j$, ou \eqref{eq:note}
appliquée à $n^j$. La troisième vient de $T_a - T_b = (a-b)(a+b+1)/2$, avec
$a = n^k$ et $b = (n-1)^k$.
\end{proof}

Ainsi $T_{n^3} = T_n T_{n^2} + T_{n-1} T_{n^2-1}$ et
$T_{n^4} = T_{n^2}^2 + T_{n^2-1}^2$. Pour $k = 2$, la dernière formule
redonne $(2n-1)(n^2-n+1) = n^3 + (n-1)^3$, le pas de la
proposition~\ref{prop:pas}. Pour un exposant impair, en revanche, $T_{n^k}$
n'est pas en général une somme de deux carrés de triangulaires : pour
$T_{n^3}$ et $2 \leq n \leq 6$, on n'en trouve que lorsque $n^3$ est
lui-même un carré ($T_{64} = T_7^2 + T_8^2$). La note dépend vraiment du
carré.

\begin{proposition}\label{prop:pas}
Pour $0 \leq a < b$,
\[
T_{b^2} - T_{a^2} = a^3 + 2(a+1)^3 + \cdots + 2(b-1)^3 + b^3
= \frac{(b^2 - a^2)(a^2 + b^2 + 1)}{2}.
\]
En particulier $T_{(a+1)^2} - T_{a^2} = a^3 + (a+1)^3 = (2a+1)(a^2+a+1)$.
\end{proposition}

\begin{proof}
Par \eqref{eq:note} écrite en $k$ et en $k-1$,
$T_{k^2} - T_{(k-1)^2} = T_k^2 - T_{k-2}^2$, et deux différences de Germain
donnent $k^3 + (k-1)^3$. On ajoute ces égalités de $k = a+1$ à $b$ : les
$T_{k^2}$ intermédiaires se détruisent, et chaque cube intérieur apparaît
deux fois, une fois comme $k^3$, une fois comme $(k-1)^3$. La seconde forme
vient de ce que $T_{b^2} - T_{a^2}$ est la somme des entiers de $a^2 + 1$ à
$b^2$, au nombre de $b^2 - a^2$ et de moyenne $(a^2 + b^2 + 1)/2$.
\end{proof}

Pour $a = 4$ : $64 + 125 = 17 + 18 + \cdots + 25 = 189$, le nombre du
feuillet.

\begin{proposition}\label{prop:puissances}
Pour tout $k \geq 1$,
\[
T_n^k \pm T_{n-1}^k = \Big(\frac{n}{2}\Big)^{k}\big[(n+1)^k \pm (n-1)^k\big].
\]
\end{proposition}

\begin{proof}
Les deux triangulaires ont le facteur commun $n/2$ :
$T_n = \frac{n}{2}(n+1)$ et $T_{n-1} = \frac{n}{2}(n-1)$. En élevant à la
puissance $k$,
\[
T_n^k = \Big(\frac{n}{2}\Big)^{k} (n+1)^k,
\qquad
T_{n-1}^k = \Big(\frac{n}{2}\Big)^{k} (n-1)^k,
\]
et l'on ajoute ou l'on retranche en mettant $(n/2)^k$ en facteur. Par la
formule du binôme,
$(n \pm 1)^k = \sum_{j=0}^{k} \binom{k}{j} n^{k-j} (\pm 1)^j$ : dans la
somme $(n+1)^k + (n-1)^k$ les termes d'indice $j$ impair se détruisent et ceux
d'indice pair doublent, dans la différence c'est l'inverse,
\[
(n+1)^k + (n-1)^k = 2\sum_{j \text{ pair}} \binom{k}{j} n^{k-j},
\qquad
(n+1)^k - (n-1)^k = 2\sum_{j \text{ impair}} \binom{k}{j} n^{k-j}. \qedhere
\]
\end{proof}

Les deux lignes du manuscrit Quaritch sont les premiers cas de la somme :
$k = 1$ donne $T_n + T_{n-1} = n^2$, c'est-à-dire
$\Delta^a + \Delta^{a-1} = \square^a$, et $k = 2$ donne
$T_n^2 + T_{n-1}^2 = \frac{n^2}{4}(2n^2 + 2) = T_{n^2}$, la note. En les
ajoutant, on obtient la dernière ligne du manuscrit,
$T_n + T_{n-1} + T_{n^2} = n^2 + T_n^2 + T_{n-1}^2$ : trois triangulaires
font trois carrés. Pour la différence, $k = 2$ redonne $n^3$, la
différence de Germain ; et pour $k = 4$, les deux lignes du manuscrit se
multiplient,
$T_n^4 - T_{n-1}^4 = (T_n^2 - T_{n-1}^2)(T_n^2 + T_{n-1}^2) = n^3\,T_{n^2}$.
Les différences $T_n^k - T_{n-1}^k$ sont répertoriées pour $k = 4$ et
$k = 5$ \cite[A168364, A393642]{oeis}, mais pas pour $k = 3$ :
$n^3(3n^2+1)/4 = 1, 26, 189, 736, \dots$, où l'on retrouve, pour $n = 3$, le
$189$ du feuillet.

Germain ajoute ensuite ses différences de $1$ à $n$ pour obtenir la formule
de Lagrange. Le même geste, à l'exposant $k$, donne toutes les sommes de
puissances impaires. Notons $S_p = 1^p + 2^p + \cdots + n^p$.

\begin{proposition}\label{prop:sommes}
Pour tout $k \geq 1$,
\[
2^{k-1}\,T_n^k = \sum_{\substack{j \leq k\\ j \text{ impair}}} \binom{k}{j}\,S_{2k-j}.
\]
\end{proposition}

\begin{proof}
Dans la proposition~\ref{prop:puissances}, le crochet de la différence vaut
$(m+1)^k - (m-1)^k = 2\sum_{j \text{ impair}} \binom{k}{j} m^{k-j}$, donc
$2^{k-1}\big(T_m^k - T_{m-1}^k\big) = \sum_{j \text{ impair}} \binom{k}{j}
m^{2k-j}$. On ajoute ces égalités de $m = 1$ à $n$ : à gauche les termes se
détruisent deux à deux et il reste $2^{k-1} T_n^k$ ; à droite viennent les
sommes $S_{2k-j}$.
\end{proof}

Comme $j$ est impair, $2k - j$ l'est aussi : seules les sommes de puissances
impaires apparaissent. Les premières lignes :
\[
\begin{array}{c|l}
k & \\ \hline
1 & T_n = S_1 \\
2 & 2\,T_n^2 = 2\,S_3 \\
3 & 4\,T_n^3 = 3\,S_5 + S_3 \\
4 & 8\,T_n^4 = 4\,S_7 + 4\,S_5 \\
5 & 16\,T_n^5 = 5\,S_9 + 10\,S_7 + S_5
\end{array}
\]
La ligne $k = 2$ est la formule de Lagrange. Le système est triangulaire :
la ligne $k$ introduit une seule somme nouvelle, $S_{2k-1}$, avec le
coefficient $k \neq 0$. On le résout de proche en proche :
\begin{gather*}
S_3 = T_n^2, \qquad
S_5 = \frac{T_n^2(4T_n - 1)}{3}, \\
S_7 = \frac{T_n^2(6T_n^2 - 4T_n + 1)}{3}, \qquad
S_9 = \frac{T_n^2(16T_n^3 - 20T_n^2 + 12T_n - 3)}{5}.
\end{gather*}
Toute somme de puissances impaires est ainsi un polynôme en $T_n$, divisible
par $T_n^2$ dès $p = 3$ : c'est le théorème de Faulhaber (1631), dont Knuth
a reconstitué la méthode \cite{knuth}. Le système lui-même vient de Tits ;
Edwards l'écrit sous forme matricielle, la matrice reprenant un coefficient
sur deux des lignes du triangle de Pascal, et en tire la divisibilité par
$T_n^2$ \cite{tits,edwards}. Les lignes $k = 3$ et $k = 4$ se
lisent aussi $S_3 + 3S_5 = 4S_1^3$ et $S_5 + S_7 = 2S_3^2$.

Parmi tous ces polynômes, la formule de Lagrange est la seule où la somme
soit une puissance pure de $T_n$, en dehors du cas trivial $S_1 = T_n$.

\begin{proposition}\label{prop:lagrange}
Si $S_p = T_n^q$ pour tout $n$, avec $p, q \geq 1$, alors $(p, q) = (1, 1)$
ou $(p, q) = (3, 2)$.
\end{proposition}

\begin{proof}
Il suffit de $n = 2$ : $S_p = 1 + 2^p$ et $T_2^q = 3^q$, donc
$2^p + 1 = 3^q$. Si $p = 1$, alors $q = 1$. Si $p \geq 2$, alors
$3^q \equiv 1 \pmod 4$, donc $q = 2r$ est pair, et
$2^p = (3^r - 1)(3^r + 1)$. Les deux facteurs sont des puissances de $2$ qui
diffèrent de $2$ : ce sont $2$ et $4$, d'où $r = 1$, $q = 2$ et $p = 3$.
C'est un cas particulier du théorème de Mihăilescu, l'ancienne conjecture
de Catalan \cite{mihailescu}, déjà connu de Levi ben Gershon au
\textsc{xiv}\textsuperscript{e}~siècle.
\end{proof}

Une autre preuve compare les coefficients dominants : $S_p$ est un
polynôme en $n$ de degré $p + 1$ et de coefficient dominant $1/(p+1)$,
$T_n^q$ un polynôme de degré $2q$ et de coefficient dominant $1/2^q$, et
$p + 1 = 2q = 2^q$ ne laisse que $q = 1$ ou $2$.

Les sommes de puissances paires échappent à ce système, mais le même geste
les atteint si l'on télescope $(2n+1)\,T_n^k$ au lieu de $T_n^k$.

\begin{proposition}\label{prop:sommes-paires}
Pour tout $k \geq 1$,
\[
2^{k-1}(2n+1)\,T_n^k
= \sum_{\substack{j \leq k\\ j \text{ pair}}} \binom{k}{j}\,S_{2k-j}
+ 2\sum_{\substack{j \leq k\\ j \text{ impair}}} \binom{k}{j}\,S_{2k-j+1}.
\]
\end{proposition}

\begin{proof}
Avec $T_m = \frac{m}{2}(m+1)$ et $T_{m-1} = \frac{m}{2}(m-1)$,
\[
(2m+1)\,T_m^k - (2m-1)\,T_{m-1}^k
= \Big(\frac{m}{2}\Big)^{k}\Big(2m\big[(m+1)^k - (m-1)^k\big]
+ \big[(m+1)^k + (m-1)^k\big]\Big).
\]
Par les deux formules du binôme établies dans la preuve de la
proposition~\ref{prop:puissances}, le premier crochet est une somme sur les
$j$ impairs et le second une somme sur les $j$ pairs, d'où
\[
2^{k-1}\big((2m+1)T_m^k - (2m-1)T_{m-1}^k\big)
= \sum_{j \text{ pair}} \binom{k}{j} m^{2k-j}
+ 2\sum_{j \text{ impair}} \binom{k}{j} m^{2k-j+1},
\]
où tous les exposants sont pairs. On ajoute de $m = 1$ à $n$ : à gauche les
termes se détruisent et il reste $2^{k-1}(2n+1)T_n^k$, puisque
$(2 \cdot 0 + 1)\,T_0 = 0$.
\end{proof}

La ligne $k$ introduit $S_{2k}$ avec le coefficient $1 + 2k \neq 0$ : le
système est encore triangulaire. Ses premières lignes, en notant $T = T_n$ :
\[
\begin{array}{c|l}
k & \\ \hline
1 & (2n+1)\,T = 3S_2 \\
2 & 2(2n+1)\,T^2 = 5S_4 + S_2 \\
3 & 4(2n+1)\,T^3 = 7S_6 + 5S_4 \\
4 & 8(2n+1)\,T^4 = 9S_8 + 14S_6 + S_4
\end{array}
\]
On les résout de proche en proche, chaque ligne donnant la nouvelle somme à
partir des précédentes :
\begin{gather*}
S_2 = \frac{(2n+1)\,T}{3}, \qquad
S_4 = \frac{(2n+1)\,T\,(6T - 1)}{15}, \\
S_6 = \frac{(2n+1)\,T\,(12T^2 - 6T + 1)}{21}, \qquad
S_8 = \frac{(2n+1)\,T\,(40T^3 - 40T^2 + 18T - 3)}{45}.
\end{gather*}
Toute somme de puissances paires est ainsi le produit de $2n + 1$ par un
polynôme en $T_n$, ce que Faulhaber savait déjà et que Jacobi a démontré en
1834 par une autre voie \cite{knuth}. Le système pair et sa matrice sont
aussi chez Tits et Edwards \cite{tits,edwards}. Ce produit n'est pas un
polynôme en $T_n$, puisque $2n + 1 = \sqrt{8T_n + 1}$. Le facteur $2n+1$
disparaît pourtant si l'on exprime tout avec $S_1$ et $S_2$.

\begin{proposition}\label{prop:s2}
Pour tout $k \geq 1$, il existe un polynôme $R_k$ à coefficients rationnels
tel que $S_{2k} = S_2 \, R_k(S_1)$ ; par exemple $R_1 = 1$,
$R_2(x) = (6x - 1)/5$, $R_3(x) = (12x^2 - 6x + 1)/7$.
\end{proposition}

\begin{proof}
Écrivons $S_{2i} = (2n+1)\,P_i(T_n)$, ce que permet la
proposition~\ref{prop:sommes-paires} : sa ligne $k$ donne
$(2k+1)\,P_k = 2^{k-1}T^k - \sum_{i<k} b_{k,i} P_i$, où les $b_{k,i}$ sont
ses coefficients. Par récurrence sur $k$, chaque $P_k$ est sans terme
constant, puisque $T^k$ et les $P_i$ précédents le sont ; donc
$P_k(T) = T\,Q_k(T)$ pour un polynôme $Q_k$. Alors
$S_{2k} = (2n+1)\,T_n\,Q_k(T_n) = 3S_2\,Q_k(S_1)$, puisque
$3S_2 = (2n+1)T_n$ et $S_1 = T_n$. On pose $R_k = 3Q_k$.
\end{proof}

Les coefficients de ces polynômes s'expriment aussi par les nombres de
Bernoulli. C'est la voie usuelle depuis Jacques Bernoulli (\emph{Ars
conjectandi}, 1713), qui donne d'un coup toutes les sommes $S_p$
\cite{knuth,edwards}. Elle est plus astucieuse et plus rapide : une fois les
nombres de Bernoulli calculés, chaque $S_p$ s'écrit directement, alors que
les systèmes des propositions~\ref{prop:sommes} et~\ref{prop:sommes-paires}
se résolvent une puissance à la fois. Ceux-ci ont pour eux de n'utiliser que
des coefficients binomiaux, et de prolonger le calcul de Germain.

\section*{Conclusion}

Le maître de Gauss pensait occuper sa classe avec $S_1$ jusqu'à $100$, et
l'écolier lui a rendu $5050$ sur-le-champ. La leçon est restée : pour un
enfant qui n'est pas sage, mieux vaut demander $S_p$ avec $p > 1$. Il lui
faudra refaire le calcul de Germain, puis résoudre l'un des deux systèmes
triangulaires, ce qui laisse le temps de réfléchir à sa conduite.

Ces sommes ne sont pas étrangères aux autres recherches de Germain. Dans la
même liasse de brouillons pour Gauss (Français 9118), elle range les nombres
de Fermat $2^{2^i}+1$ parmi les $p^4 + q^4$ \cite[vue~93]{fr9118} et annonce
une preuve du dernier théorème de Fermat pour l'exposant $n = p - 1$, $p$
premier de la forme $8k+7$ \cite[vue~44]{fr9118}, preuve que Del~Centina
édite et analyse \cite[annexe~1]{delcentina2008} : les sommes de puissances,
arrivées par une question de Lagrange, y côtoient ses recherches sur
l'équation de Fermat \cite{laubenbacher-pengelley}.

\section*{Sources et vérification}

Tous les énoncés de l'article sont démontrés en Lean~4 avec mathlib, dans
le dépôt \url{https://github.com/Commutator-IO/GermainArchivesProofs} :
\begin{itemize}
\item la note et la proposition~\ref{prop:nicomaque} :
  \path{NumberTheory/Naf4073Note.lean} ;
\item les propositions~\ref{prop:produit} à~\ref{prop:puissances} :
  \path{NumberTheory/Naf4073Triangular.lean} ;
\item les propositions~\ref{prop:sommes}, \ref{prop:sommes-paires} et~\ref{prop:s2} :
  \path{Algebra/BigOperators/Naf4073PowerSums.lean} ;
\item la proposition~\ref{prop:lagrange} :
  \path{NumberTheory/Naf4073Gersonides.lean}.
\end{itemize}
La formule du feuillet y est établie dans tout corps où $2 \neq 0$, et la
proposition~\ref{prop:note} sous la forme $T_n^2 + T_{n+1}^2 = T_{(n+1)^2}$
pour tout $n$, qui évite la soustraction tronquée des entiers naturels ; la
proposition~\ref{prop:sommes} y est indexée par $m = k - j$.

La transcription, les recherches bibliographiques, la rédaction de l'article
et les preuves Lean ont été réalisées avec l'aide d'un modèle de langue
(Claude, d'Anthropic), sous la direction de l'auteur. Les lectures des
manuscrits citées ici ont été relues par l'auteur sur les images de Gallica.

\section*{Remerciements}

L'auteur remercie G.~Essl, qui a reconnu dans le manuscrit publié par
Alexanderson l'identité du feuillet de NAF 4073 et la lui a signalée,
A.~Fiocca, qui a bien voulu répondre à ses questions sur la note, son
écriture et le fonds de la Biblioteca Moreniana, ainsi que C.~\& C.~Vuong
pour leur relecture.

\appendix

\section{Les sommes $S_1$ à $S_{10}$}\label{sec:annexe}

Pour $1 \leq p \leq 10$, la somme $S_p = 1^p + 2^p + \cdots + n^p$ en fonction
de $n$, puis de $T = T_n$ : un polynôme en $T$ pour $p$ impair
(proposition~\ref{prop:sommes}), le produit de $2n + 1$ par un polynôme en
$T$ pour $p$ pair (proposition~\ref{prop:sommes-paires}). Ce sont, pour
$p = 1$ à $10$, les suites A000217, A000330, A000537 à A000542, A007487 et
A023002 de l'OEIS \cite{oeis}. Les formules ont
été obtenues par la résolution des deux systèmes et vérifiées pour
$0 \leq n < 60$.

{\small
\allowdisplaybreaks
\begin{align*}
S_{1} &= \tfrac{1}{2}\big(n^{2} + n\big) \\*
&= T \\[4pt]
S_{2} &= \tfrac{1}{6}\big(2n^{3} + 3n^{2} + n\big) \\*
&= \tfrac{2n+1}{3}\,T \\[4pt]
S_{3} &= \tfrac{1}{4}\big(n^{4} + 2n^{3} + n^{2}\big) \\*
&= T^{2} \\[4pt]
S_{4} &= \tfrac{1}{30}\big(6n^{5} + 15n^{4} + 10n^{3} - n\big) \\*
&= \tfrac{2n+1}{15}\,(6T^{2} - T) \\[4pt]
S_{5} &= \tfrac{1}{12}\big(2n^{6} + 6n^{5} + 5n^{4} - n^{2}\big) \\*
&= \tfrac{1}{3}\,(4T^{3} - T^{2}) \\[4pt]
S_{6} &= \tfrac{1}{42}\big(6n^{7} + 21n^{6} + 21n^{5} - 7n^{3} + n\big) \\*
&= \tfrac{2n+1}{21}\,(12T^{3} - 6T^{2} + T) \\[4pt]
S_{7} &= \tfrac{1}{24}\big(3n^{8} + 12n^{7} + 14n^{6} - 7n^{4} + 2n^{2}\big) \\*
&= \tfrac{1}{3}\,(6T^{4} - 4T^{3} + T^{2}) \\[4pt]
S_{8} &= \tfrac{1}{90}\big(10n^{9} + 45n^{8} + 60n^{7} - 42n^{5} + 20n^{3} - 3n\big) \\*
&= \tfrac{2n+1}{45}\,(40T^{4} - 40T^{3} + 18T^{2} - 3T) \\[4pt]
S_{9} &= \tfrac{1}{20}\big(2n^{10} + 10n^{9} + 15n^{8} - 14n^{6} + 10n^{4} - 3n^{2}\big) \\*
&= \tfrac{1}{5}\,(16T^{5} - 20T^{4} + 12T^{3} - 3T^{2}) \\[4pt]
S_{10} &= \tfrac{1}{66}\big(6n^{11} + 33n^{10} + 55n^{9} - 66n^{7} + 66n^{5} - 33n^{3} + 5n\big) \\*
&= \tfrac{2n+1}{33}\,(48T^{5} - 80T^{4} + 68T^{3} - 30T^{2} + 5T)
\end{align*}
}

\end{document}